\documentclass[11pt,a4paper,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=156mm,top=27mm,bottom=25mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{15,70,95}
\usepackage[unicode,colorlinks,allcolors=linkink,bookmarksnumbered,bookmarksdepth=1]{hyperref}
\hypersetup{pdftitle={The Henniart--Oi conjecture on Swan exponents},
 pdfauthor={Wenxuan Chen},
 pdfsubject={Ramification of symmetric and exterior squares in residue characteristic two},
 pdfkeywords={Swan exponent, wild inertia, symmetric square, exterior square, Frobenius-Schur indicator}}
\numberwithin{equation}{section}
\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\fp}{\mathfrak p}
\newcommand{\one}{\mathbf 1}
\newcommand{\ext}{\mathord{\textstyle\bigwedge\nolimits^{2}}}
\DeclareMathOperator{\Sw}{Sw}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\codim}{codim}
\makeatletter
\g@addto@macro\abstract{\normalsize}
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip 8pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip 8pt}
\makeatother
\title[The Henniart--Oi conjecture on Swan exponents]{The Henniart--Oi conjecture on Swan exponents}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{20 December 2026}

\begin{document}
\begin{abstract}
Let $F$ be a local field of residue characteristic two.
We prove the conjecture of Henniart and Oi
$\operatorname{Sw}(\operatorname{Sym}^2 V)-\operatorname{Sw}(\bigwedge^2 V)\leq\operatorname{Sw}(V)$
for every finite-dimensional complex Galois representation $V$ of
finite image over $F$. For a nonlinear irreducible representation
of wild inertia, the first reducible restriction in
the ramification filtration yields a quadratic character that permits
induction on the dimension. For totally wildly ramified extensions,
an irreducible orthogonal representation of dimension $n>1$ has gap
at least three. In mixed characteristic its only possible even gap
is $2n v_F(2)$. We determine all possible gaps after a finite unramified
extension of $F$. Over each fixed $F$, as the finite Galois extension
varies, wildly ramified irreducible orthogonal representations attaining
equality exist precisely in dimensions divisible by four. The main
inequality is formalized in Lean 4.
\end{abstract}
\maketitle

\section{Introduction}

Let $F$ be a nonarchimedean local field, let $L/F$ be a finite Galois
extension, and write $G=\Gal(L/F)$. For a finite-dimensional complex
representation $V$ of $G$, put
\[
 \Delta_F(V)=\Sw_F(\Sym^2 V)-\Sw_F(\ext V),\qquad
 D_F(V)=\Sw_F(V)-\Delta_F(V).
\]
The two squares occur as adjoint representations of dual groups in
the local Langlands correspondence for classical groups. Their Swan
exponents enter the formal degree formula, as explained by Henniart
and Oi in \cite[\S4]{HO}.

The character of the virtual representation $\Sym^2 V-\ext V$ is
$g\mapsto\chi_V(g^2)$. In odd residue characteristic squaring permutes
the elements of every positive ramification group. Consequently
$\Delta_F(V)=\Sw_F(V)$, as in \cite[Theorem~4.1]{AM}
and \cite[Proposition~2.3]{HO}. In residue characteristic two, even the
sign of the contribution of a single group to $D_F(V)$ can vary.
Henniart and Oi proved $0\le\Delta_F(V)\le 2\Sw_F(V)$ and conjectured
that the factor $2$ could be dropped. They proved this in dimension
two, for representations induced from characters along cyclic
extensions, and in several cases determined by the last ramification
groups \cite[Theorems 2.6 and 3.6, Propositions 3.8--3.10]{HO}.

Throughout the rest of the paper the residue characteristic is two.
Write $I=G_0$ and $P=G_1$ for inertia and wild inertia, with lower
numbering. Normalize $v_F$ by $v_F(F^\times)=\Z$, and put $e_F=v_F(2)$ with
the convention $v_F(0)=+\infty$.

\begin{mainresult}\label{thm:main}
For every $V$ one has
\begin{equation}\label{eq:main}
 \Sw_F(\Sym^2 V)-\Sw_F(\ext V)\ \le\ \Sw_F(V).
\end{equation}
If $V|_P$ has a nontrivial irreducible constituent which is not
symplectic, the inequality is strict. In characteristic zero one has
the additional sharp bound
\begin{equation}\label{eq:mixed}
 0\le D_F(V)\le 2v_F(2)\bigl(\dim V-\dim V^P\bigr).
\end{equation}
\end{mainresult}

Inequality~\eqref{eq:main} is Conjecture~1.8, restated as
Conjecture~3.1, of \cite{HO}. It includes local fields of characteristic
two. We call $L/F$ \emph{totally wildly ramified} if $G=P$.
Henniart and Oi adopt this hypothesis after Conjecture~3.2 and use
it again in the proof of Proposition~3.13. Under this convention the
strict inequality of their Conjecture~3.14 follows from Theorem~\ref{thm:main}.
For this case we determine all possible gaps up to unramified
extension of the base field.

\begin{mainresult}\label{thm:orth}
Suppose $G=P$ and $V$ is irreducible and orthogonal of dimension
$n>1$. Then $n$ is a power of two and
\begin{equation}\label{eq:spectrum}
 D_F(V)\in
 \begin{cases}
  \{3,5,7,\ldots\}, & \operatorname{char}F=2,\\
  \{s\in 2\Z+1:3\le s<2ne_F\}\cup\{2ne_F\}, & \operatorname{char}F=0,
 \end{cases}
\end{equation}
where $e_F=v_F(2)$ in mixed characteristic. In the second case
$D_F(V)$ is even if and only if $\Sw_F(\det V)=2e_F$.

Conversely, for each $F$ and each power of two $n>1$ there is a
single finite unramified extension $F'/F$ over which every value in
\eqref{eq:spectrum} occurs for some totally wildly ramified extension
and some irreducible orthogonal representation of dimension $n$.
\end{mainresult}

A nontrivial quadratic character of a totally wildly ramified group
has gap equal to its Swan exponent, which can be one. Dropping the
hypothesis $G=P$ has a different effect. An orthogonal irreducible
can restrict to wild inertia as two copies of a symplectic
representation, each attaining equality in~\eqref{eq:main}.

\begin{mainresult}\label{thm:exist}
Fix $F$ and let $n$ be a positive integer. There exists a wildly
ramified irreducible orthogonal complex representation of
$\Gal(\overline F/F)$ of finite image and dimension $n$ with
\mbox{$D_F(V)=0$} if and only if $4\mid n$. For $n=4k$ one can attain
\[
 \bigl(\Sw_F(V),\Sw_F(\Sym^2 V),\Sw_F(\ext V)\bigr)
       =\bigl(6k,\,3k(2k+1),\,3k(2k-1)\bigr).
\]
Every wildly ramified irreducible orthogonal $V$ with $D_F(V)=0$
admits a nontrivial unramified quadratic self-twist. In particular, if the residue degree of $L/F$
is odd, then every wildly ramified irreducible orthogonal
representation of $G$ satisfies strict inequality in~\eqref{eq:main}.
\end{mainresult}

\subsection*{The idea of the proof}
It suffices to work with $G=P$ and $V$ irreducible. Assume for now
that $\dim V>1$. Henniart and Oi considered induction
from a subgroup of index two \cite[\S3.5]{HO}. The issue is to control
the change in $D$ under this induction. We choose the subgroup using
the last $j$ for which $V|_{G_j}$ is irreducible. A line in
$\End_{G_{j+1}}(V)$ supplies a quadratic character of $G$ that is
nontrivial on $G_j$ and trivial on $G_{j+1}$. Over its quadratic
field $E$, the representation splits into two conjugate halves.
For either half $\sigma$, all terms beyond $j$ contribute equally to
$D_F(V)$ and $D_E(\sigma)$.

On the first $j$ groups let $c$ and $t$ measure the lengths, in upper
numbering, for which the respective restrictions of $V$ and $\sigma$
are not self-dual. We obtain
\[
 D_F(V)=D_E(\sigma)+\varepsilon(t-c),\qquad 0\le c\le t,
\]
where $\varepsilon$ is the Frobenius--Schur indicator at $G_j$.
The induction proves $D_E(\sigma)\ge t$. This gives the required
bound even when the indicator is $-1$.

Applying the comparison over intermediate fields gives strict
inequalities for the truncated sums of breaks
(Proposition~\ref{prop:tails}). For orthogonal representations we
combine this with Serre's parity theorem for Artin conductors.
The same involution that cuts the dimension in half explains why
an even gap must attain the upper bound in~\eqref{eq:mixed}.
To realize the other gaps we vary a quadratic character on the
first three unit groups while keeping its prescribed Swan exponent.

\section{The comparison}\label{sec:comparison}

\subsection{A signed sum}
We use the lower ramification groups
\[
 G_i=\{g\in G : gx-x\in\fp_L^{i+1}\text{ for all }x\in\OO_L\}
 \qquad (i\ge0).
\]
Set $w_i=|G_i|/|I|$. Thus
\begin{equation}\label{eq:swan}
 \Sw_F(V)=\sum_{i\ge1}w_i\codim V^{G_i}.
\end{equation}
We use compatibility of lower numbering with subgroups and of upper
numbering with quotients \cite[Ch.~IV, Propositions 2 and 14]{LF}.
In particular, Swan exponents of representations of finite
image may be computed in a common finite Galois extension. They are
integers, by the Swan character formula \cite[Ch.~19]{LR}.
All representations of absolute Galois groups below are continuous
and of finite image.

For a finite group $J$ and a representation $X$ of $J$, put
\[
 b_J(X)=\frac1{|J|}\sum_{g\in J}\chi_X(g^2)-\dim X^J .
\]
The average is $\dim(\Sym^2 X)^J-\dim(\ext X)^J$. Indeed, the
difference of the two characters at $g$ is $\chi_X(g^2)$, as one sees
by diagonalizing $g$. For an irreducible $X$ the two invariant
dimensions sum to $\dim\Hom_J(X^\vee,X)$. Thus $b_J$ vanishes on
$\one$ and on irreducibles which are not self-dual. On a nontrivial
irreducible it is $1$ in the orthogonal case and $-1$ in the symplectic
case. We use these signs for the two types of nondegenerate invariant
bilinear form.

Both $b_J$ and $D_F$ are additive on direct sums. Since
$\dim\Sym^2 V-\dim\ext V=\dim V$, formula~\eqref{eq:swan} gives
the first of the following expressions. We introduce the second to
strengthen~\eqref{eq:mixed}.
\begin{equation}\label{eq:indicators}
 D_F(V)=\sum_{i\ge1} w_i b_{G_i}(V),\qquad
 A_F(V)=\sum_{i\ge1} w_i |b_{G_i}(V)|.
\end{equation}
Here $b_{G_i}(V)$ means $b_{G_i}(V|_{G_i})$. The elementary bound
$b_J(X)\le\codim X^J$, applied constituent by constituent, gives
the known inequality $\Delta_F(V)\ge0$.

Put $K=L^P$. The positive lower groups for $L/K$ are the original
$G_i$ and its inertia group is $P$. Hence
\begin{equation}\label{eq:wild}
 D_F(V)=\frac{|P|}{|I|}D_K(V|_P),\qquad
 A_F(V)=\frac{|P|}{|I|}A_K(V|_P).
\end{equation}
For the comparison it suffices to treat nontrivial irreducibles of
a totally wildly ramified group. One can also divide out the kernel
of each such irreducible, since upper numbering passes to quotients.
This explains the equivalence of Conjectures 3.1 and 3.2 in \cite{HO}.
For the induction we keep the field $L$ fixed and allow kernels.

\subsection{Characters}
For $r\ge1$ put $U_F^r=1+\fp_F^r$. We identify finite order
characters of the absolute Galois group with continuous finite order
characters of $F^\times$ by local reciprocity. A character of positive Swan exponent $a$ is
nontrivial on $U_F^a$ and trivial on $U_F^{a+1}$. Restriction of
Galois characters corresponds to composition with the norm, and
transfer corresponds to inclusion of multiplicative groups
\cite[Ch.~XIII, \S4, Proposition~10 and Ch.~XV, \S2, Theorem~2]{LF}.

\begin{lemma}\label{lem:line}
Let $\chi$ be a character of $F^\times$ of finite order and put
$a=\Sw_F(\chi)$, $b=\Sw_F(\chi^2)$. Then
\[
 a-b\ge\min(b,e_F),\qquad
 a>2e_F\ \Longrightarrow\ b=a-e_F .
\]
In particular, a quadratic character has Swan exponent at most $2e_F$.
If its Swan exponent is positive and even, it equals $2e_F$.
\end{lemma}

\begin{proof}
We use the calculation of \cite[Lemma~3.5]{HO}, with $v_F$ normalized
in the field of the character. If $b>0$, choose $x\in U_F^b$ with $\chi(x^2)\ne1$. Since
$x^2\in U_F^{\min(2b,b+e_F)}$, we have
$a\ge\min(2b,b+e_F)$. This also holds for $b=0$.
If $a>2e_F$, put $r=a-e_F$. The first inequality gives $b\le r$.
As $r>e_F$, squaring induces an isomorphism
$U_F^r/U_F^{r+1}\to U_F^a/U_F^{a+1}$, given in additive coordinates
by multiplication by $2$. Thus $b\ge r$ as well.

For a quadratic character this rules out $a>2e_F$. If $a=2r$ with
$0<r<e_F$, squaring maps $U_F^r/U_F^{r+1}$ onto
$U_F^{2r}/U_F^{2r+1}$, by Frobenius on the residue field. A quadratic
character trivial on $U_F^{2r+1}$ would then be trivial on $U_F^{2r}$.
\end{proof}

\subsection{The last irreducible restriction}
Suppose now that $G=P$ and $V$ is nontrivial and irreducible.
Let $j$ be the largest positive integer for which $V|_{G_j}$ is
nontrivial and irreducible. These two properties hold for all
$1\le i\le j$. Put
\begin{equation}\label{eq:mc}
 m=m(V)=\sum_{i=1}^j w_i,\qquad
 c=c(V)=\sum_{\substack{1\le i\le j\\ V|_{G_i}\not\simeq V^\vee|_{G_i}}}w_i,
 \qquad \varepsilon=b_{G_j}(V).
\end{equation}
Once a restriction is self-dual, its form remains nondegenerate on
restriction to all subsequent groups. While the restriction stays
irreducible the sign is therefore constant. The contribution of
$i\le j$ to $D_F(V)$ is $\varepsilon(m-c)$.

\begin{lemma}\label{lem:cut}
Suppose $\dim V>1$. There is a quadratic character $\eta$ of $G$
which is nontrivial on $G_j$ and trivial on $G_{j+1}$, and an
involution $T\in\End(V)$ satisfying
\begin{equation}\label{eq:twist}
 gTg^{-1}=\eta(g)T \qquad(g\in G).
\end{equation}
For $H=\ker\eta$, $E=L^H$ and $H_i=H\cap G_i$ we have
\begin{equation}\label{eq:index}
 [G_i:H_i]=2\quad (1\le i\le j),\qquad
 H_i=G_i\quad (i>j),\qquad
 m=\Sw_F(\eta)\le 2e_F=e_E.
\end{equation}
The $+1$ eigenspace $\sigma$ of $T$ is an $H$-representation of
dimension $\frac12\dim V$. For $1\le i\le j$ its restriction to
$H_i$ is nontrivial and irreducible, and
\begin{equation}\label{eq:induced}
 V|_{G_i}\simeq\Ind_{H_i}^{G_i}(\sigma|_{H_i}).
\end{equation}
\end{lemma}

\begin{proof}
Write $J=G_j$ and $N=G_{j+1}$. The quotient $J/N$ is an elementary
abelian $2$-group central in $G/N$. Indeed, the map sending $g\in J$
to the residue of $(g\pi-\pi)/\pi^{j+1}$, for a uniformizer $\pi$ of
$L$, embeds $J/N$ in the additive residue group
\cite[Ch.~IV, \S2]{LF}. Conjugation by $G=G_1$ preserves this
coefficient since $G_1$ acts trivially on the residue field and
$g\pi/\pi\equiv1\bmod\fp_L$ for $g\in G_1$.

The restriction to $N$ is reducible, so $\dim\End_N(V)>1$.
Its $J$-fixed subspace consists of the scalars. Choose a nonzero
operator $T$ in a nontrivial eigenspace for the conjugation action
of $J/N$, of character $\lambda$. The kernel and image of $T$ are
$J$-stable, so $T$ is invertible. Any other operator in this
eigenspace is a scalar multiple of $T$ by Schur's lemma.
Centrality of $J/N$ now makes the line $\C T$ stable under all of
$G$. The resulting character $\eta$ restricts to $\lambda$ on $J$
and is trivial on $N$. Since $T^2$ commutes with $J$, it is a
nonzero scalar. Thus $\eta^2=1$, and rescaling gives $T^2=1$.

The two claims about indices follow from the restrictions of $\eta$
to $J$ and $N$. They give $m=\Sw_F(\eta)$ by~\eqref{eq:swan}.
Lemma~\ref{lem:line} gives the bound, and $E/F$ is totally ramified
of degree two.

For each $1\le i\le j$, choose $g_i\in G_i\setminus H_i$. The two
eigenspaces of $T$ are preserved by $H_i$ and interchanged by $g_i$.
This gives~\eqref{eq:induced}. If $W$ were a nonzero proper
$H_i$-submodule of $\sigma$, then $W\oplus g_iW$ would be a nonzero
proper $G_i$-submodule of $V$, since $g_i^2\in H_i$. If $H_i$ acted
trivially on $\sigma$, then $V|_{G_i}$ would factor through a group
of order two, contrary to irreducibility in dimension greater than one.
\end{proof}

\subsection{The change in the two sums}
Use primes for the data of $\sigma$ over $E$. In particular $m'$ and
$c'$ refer to the full interval of nontrivial irreducible restrictions
of $\sigma$. On the shorter interval used for $V$, put
\[
 t=\sum_{\substack{1\le i\le j\\
     \sigma|_{H_i}\not\simeq \sigma^\vee|_{H_i}}}w_i.
\]

\begin{lemma}\label{lem:change}
With the notation of Lemma~\ref{lem:cut}, the lengths and the
two sums satisfy
\begin{gather}
 m'\ge m,\qquad c\le t=\min(c',m)\le e_E,\label{eq:lengths}\\
 D_F(V)=D_E(\sigma)+\varepsilon(t-c),\qquad
 A_F(V)=A_E(\sigma)+t-c. \label{eq:change}
\end{gather}
\end{lemma}

\begin{proof}
For $1\le i\le j$ the two weights $|H_i|/|H|$ and $w_i$ agree.
Lemma~\ref{lem:cut} gives $m'\ge m$, and the indices where $\sigma$
is not self-dual form an initial interval of its irreducible
restrictions. Thus $t=\min(c',m)$.
A nondegenerate invariant form on $\sigma|_{H_i}$ induces one of
the same sign on $V|_{G_i}$. Put the given form on each coset copy
and take the two copies orthogonal. It follows that $c\le t$ and that the
two signs agree whenever the smaller representation is self-dual
in this interval. The last inequality in~\eqref{eq:lengths} follows
from~\eqref{eq:index}.

The first $j$ terms of the signed sums contribute
$\varepsilon(m-c)$ and $\varepsilon(m-t)$. If $\varepsilon=0$ then
$c=t=m$. The corresponding absolute sums contribute $m-c$ and $m-t$.
For $i>j$ we have $G_i=H_i$ and $V$ restricts to the sum of
$\sigma$ and its conjugate on this group. The two values of $b_{G_i}$
agree by normality of $G_i$ in $G$. Their multiplicity two is exactly
the factor by which the weight increases over $E$. The terms beyond
$j$ therefore agree in both sums, proving~\eqref{eq:change}.
\end{proof}

\subsection{Induction on the dimension}

\begin{proposition}\label{prop:induction}
For $G=P$ and $V$ nontrivial and irreducible of dimension $n$,
\begin{equation}\label{eq:lower}
 D_F(V)\ge\min(c,e_F),\qquad
 D_F(V)\ge c\ \text{ if } n>1,\qquad
 D_F(V)\ge m-c\ \text{ if }\varepsilon=1.
\end{equation}
In characteristic zero we also have
\begin{equation}\label{eq:variation}
 A_F(V)+\min(c,e_F)\le 2e_F n.
\end{equation}
\end{proposition}

\begin{proof}
We induct simultaneously over all base fields and totally wildly
ramified extensions. For a character $\chi$, in the notation of
Lemma~\ref{lem:line}, we have $m=a$, $c=b$ and $D=A=a-b$.
Indeed, a character becomes self-dual precisely when its square
becomes trivial. This proves~\eqref{eq:lower} by the lemma.
If $a\le 2e_F$, then $A+\min(b,e_F)\le a$. If $a>2e_F$, the
left side is $2e_F$, since $b=a-e_F$.

Suppose $n>1$ and choose $H,E,\sigma$ as in Lemma~\ref{lem:cut}.
By induction and~\eqref{eq:lengths},
\[
 D_E(\sigma)\ge\min(c',e_E)\ge t .
\]
Even for $\varepsilon=-1$, formula~\eqref{eq:change} now gives
$D_F(V)\ge t-(t-c)=c$. If $\varepsilon=1$ and $t=m$, we get
$D_F(V)\ge 2m-c$. If $\varepsilon=1$ and $t<m$, then
$c'=t$ and $\sigma|_{H_j}$ is self-dual. Its sign is $1$ by
\eqref{eq:induced} and stays so through the last irreducible
restriction of $\sigma$. Thus $D_E(\sigma)\ge m'-t\ge m-t$,
which gives $D_F(V)\ge m-c$.

Finally, in characteristic zero, the same calculation with absolute
values gives
\[
 \begin{aligned}
 A_F(V)+\min(c,e_F)
   &\le A_E(\sigma)+t\\
   &\le A_E(\sigma)+\min(c',e_E)
    \le 2e_E\dim\sigma=2e_F n .
 \end{aligned}
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For a nontrivial irreducible of $P$ the lower bound is positive if
it is orthogonal, since then $\varepsilon=1$ and $c=0$. If it is
not self-dual, the first group already contributes one to $c$.
Every other constituent contributes a nonnegative amount.
Equation~\eqref{eq:wild} and additivity prove~\eqref{eq:main} and
the strictness assertion.

For the upper bound, apply~\eqref{eq:variation} over $K=L^P$ and use
the triangle inequality on each ramification group. Trivial constituents
contribute zero. Since $e_K=e_F|I|/|P|$, we obtain
\begin{equation}\label{eq:absolute}
 D_F(V)\le A_F(V)\le 2e_F\codim V^P .
\end{equation}
For a uniformizer $\varpi$ of $F$, the nontrivial automorphism of
$F(\sqrt{\varpi})/F$ moves $\sqrt{\varpi}$ by an element of valuation
$2e_F+1$ in the extension. The quadratic character has Swan exponent
$2e_F$ and trivial square, giving equality.
\end{proof}

\begin{remark}\label{rem:cross}
The same choice of subgroup controls the cross terms in
\cite[\S3.5]{HO}. With the convention of \cite[Proposition~A.1]{HO},
write $\tau$ for the summand of $\Sym^2 V$ consisting of products
of vectors in different coset copies. In $\ext V$ the corresponding
summand is $\tau\otimes\eta$. For any totally ramified quadratic extension $E/F$ and any
representation $X$ of the corresponding subgroup $H$, the induction
formula \cite[\S2.1.4]{HO} gives
\begin{equation}\label{eq:induction}
 \Sw_F(\Ind_H^G X)=\Sw_E(X)+\dim(X)\Sw_F(\eta).
\end{equation}
Indeed, the correction depends only on $\dim X$ and is determined
by $\Ind_H^G\one=\one\oplus\eta$. Applying this to the two pure
squares and to $\sigma$ gives
\[
 \Sw_F(\tau)-\Sw_F(\tau\otimes\eta)
     =D_E(\sigma)-D_F(V)=-\varepsilon(t-c).
\]
This order of subtraction follows from putting $\tau$ in the
symmetric square. It reverses the order in the displayed conductor
calculation in \cite[\S3.5]{HO}. In particular the absolute difference
is at most $D_E(\sigma)$ for the subgroup of Lemma~\ref{lem:cut}.
\end{remark}

\section{Strict comparison after truncation}\label{sec:tails}

Let $X=V\oplus\ext V$ and $Y=\Sym^2 V$. These have the same dimension,
say $N$. Write $x_1\ge\cdots\ge x_N$ and $y_1\ge\cdots\ge y_N$ for their
upper ramification breaks, counted with multiplicity and padded with
zeros for the tame part. Thus, off the breaks,
$\#\{i:x_i>u\}=\codim X^{G^u}$ for $u>0$, and similarly for $Y$.
For $z\in\mathbb R$, let $z_+=\max(z,0)$.

\begin{proposition}\label{prop:tails}
If $\lambda$ is the largest break of $V$, taken to be zero when
$V$ is tame, then
\[
 R(u)=\sum_{i=1}^N(x_i-u)_+-\sum_{i=1}^N(y_i-u)_+\ge0
 \qquad (u\ge0).
\]
The inequality is strict for $0<u<\lambda$, even when $R(0)=0$.
In particular, $\sum_{i=1}^k x_i\ge\sum_{i=1}^k y_i$ for $1\le k\le N$.
\end{proposition}

\begin{proof}
Put $\varphi(r)=\sum_{i=1}^r w_i$ for integers $r\ge0$.
This is the change from lower to upper numbering.
With $f_i=w_i b_{G_i}(V)$ and $T_r=\sum_{i>r}f_i$ we have
$R(\varphi(r))=T_r$. Indeed, the difference of the two codimensions
on the interval from $\varphi(i-1)$ to $\varphi(i)$ is $b_{G_i}(V)$.
Also $T_0=D_F(V)\ge0$ by Theorem~\ref{thm:main}.

For $j\ge1$ apply the same theorem over $L^{G_j}$. The first $j$
positive lower groups of $L/L^{G_j}$ are all $G_j$, and the later
ones are unchanged. Thus
\[
 M_j:=w_jD_{L^{G_j}}(V|_{G_j})
     =j f_j+T_j=jT_{j-1}-(j-1)T_j\ge0 .
\]
Dividing by $j(j-1)$ and summing gives the identity
\begin{equation}\label{eq:tails}
 T_r=\sum_{j>r}\frac{r}{j(j-1)}M_j\qquad(r\ge1).
\end{equation}
Only finitely many terms are nonzero.

Suppose $V$ is wildly ramified and let $s$ be the last index at which
$G_s$ acts nontrivially on $V$. Then $\lambda=\varphi(s)$.
Since $G_s/G_{s+1}$ has exponent two, every $g\in G_s$ satisfies
$\chi_V(g^2)=\dim V$. Hence
\[
 M_s=s w_s\codim V^{G_s}>0.
\]
It follows that $T_r>0$ for $1\le r<s$. If $s=1$, then $T_0=M_1>0$.
Linear interpolation between consecutive $\varphi(r)$ now gives the
asserted strictness. Both sums vanish for $u\ge\lambda$.
Finally, for any decreasing list of nonnegative numbers,
\[
 \sum_{i=1}^k x_i=\min_{u\ge0}\left(ku+\sum_{i=1}^N(x_i-u)_+\right),
\]
as is seen by taking $u=x_k$. Comparing the two minima proves the
last assertion.
\end{proof}

\begin{corollary}\label{cor:strict}
Suppose $G=P$ and $V$ is irreducible and orthogonal of dimension
greater than one. Then $D_F(V)\ge m(V)+1$.
\end{corollary}

\begin{proof}
Take $j$ as in~\eqref{eq:mc}. If $G_{j+1}$ acted trivially, the
irreducible restriction to $G_j$ would factor through an abelian
group. Thus $j<s$. The first $j$ indicators are all $1$, so
$D_F(V)=m(V)+T_j>m(V)$ by~\eqref{eq:tails}. Both sides are integers,
since $m(V)=\Sw_F(\eta)$ by Lemma~\ref{lem:cut}.
\end{proof}

\section{The possible gaps for an orthogonal representation}\label{sec:gap}

\subsection{The even case}
Let $a_F(X)=\Sw_F(X)+\codim X^I$ be the Artin conductor exponent.
We use Serre's parity theorem \cite{SerreParity} for an orthogonal
representation $X$,
\begin{equation}\label{eq:serre}
 a_F(X)\equiv a_F(\det X)\pmod 2 .
\end{equation}
This holds also in residue characteristic two. See
\cite[\S4, Corollary~4.1 and the preceding paragraph]{Mat} for the
statement in this generality.

\begin{lemma}\label{lem:det}
If $G=P$ and $V$ is nontrivial, irreducible and orthogonal, then
\[
 D_F(V)\equiv 1+a_F(\det V)\pmod 2.
\]
Consequently an even gap is possible only in mixed characteristic,
where it is equivalent to $\Sw_F(\det V)=2e_F$.
\end{lemma}

\begin{proof}
The representation $V\otimes V$ is orthogonal with trivial
determinant. Its invariant space has dimension one, whereas
$V^G=0$. Writing $n=\dim V$ and using~\eqref{eq:serre} twice gives
\[
 \begin{aligned}
 D_F(V)&\equiv\Sw_F(V)+\Sw_F(V\otimes V)\\
       &\equiv a_F(\det V)-n-(n^2-1)
        \equiv 1+a_F(\det V)\pmod2.
 \end{aligned}
\]
A nontrivial determinant is a wildly ramified quadratic character,
so its Artin exponent is one more than its positive Swan exponent.
Now apply Lemma~\ref{lem:line}.
\end{proof}

\begin{proposition}\label{prop:even}
In mixed characteristic, under the hypotheses of Lemma~\ref{lem:det},
an even gap satisfies $D_F(V)=2e_F\dim V$.
\end{proposition}

\begin{proof}
We induct on $n=\dim V$. For $n=1$ this is Lemma~\ref{lem:det},
since $V^2=\one$ as a character. For $n>1$, choose $\eta,T,H,E,\sigma$
as in Lemma~\ref{lem:cut}. Write $T^*$ for the adjoint relative to
the invariant symmetric bilinear form. Taking adjoints commutes with
conjugation by $G$. The character line of $T$ is one-dimensional,
so $T^*=T$ or $T^*=-T$.

If $T^*=T$, its eigenspaces are mutually orthogonal and nondegenerate.
Then $\sigma$ is orthogonal, $c=t=0$ and
$D_F(V)=D_E(\sigma)$ by~\eqref{eq:change}. Apply induction, using
$e_E\dim\sigma=e_F n$.

If $T^*=-T$, the two eigenspaces are totally isotropic and are
paired perfectly. Put $d=n/2$. In dual bases, an isometry preserving
both spaces has blocks $A$ and $(A^{-1})^{\mathsf t}$, hence
determinant one. An isometry interchanging the spaces differs from
the block interchange by such an isometry. Thus
\[
                       \det V=\eta^d.
\]
By Lemma~\ref{lem:det}, $d$ is odd and $m=\Sw_F(\eta)=2e_F$.
Irreducible degrees of a finite $2$-group are powers of two, so
$d=1$. For $1\le i\le j$, the two $H_i$-characters on the eigenspaces
are inverse to each other and distinct. Indeed, by Frobenius
reciprocity, a character equal to its conjugate would give a
reducible induction in~\eqref{eq:induced}. Thus $t=m$. As $c=0$ and
$\varepsilon=1$, the induction estimate of
Proposition~\ref{prop:induction} gives
\[
 D_F(V)=D_E(\sigma)+m\ge 2m=4e_F=2e_F n.
\]
The reverse inequality is~\eqref{eq:mixed}.
\end{proof}

For $n>1$, Corollary~\ref{cor:strict} gives $D_F(V)\ge m+1\ge2$.
An odd gap is therefore at least three, and an even one is at least
four by Proposition~\ref{prop:even}. Together with~\eqref{eq:mixed}
this proves the necessity in Theorem~\ref{thm:orth}.

\subsection{Choosing a quadratic character with a free orbit}
We now prove sufficiency. In equal characteristic, inequalities of
the form $s<2e_E$ mean that $s$ is finite.

\begin{lemma}\label{lem:orbit}
Let $E/K$ be a totally ramified elementary abelian extension of
degree $n>1$ with group $B$ and $B_1=B$, $B_2=1$. Suppose that
the common residue field $k$ has order $q>4(n-1)+1$.
For every odd integer $3\le s<2e_E$, and also for $s=2e_E$ in
mixed characteristic, there is a quadratic character $\chi$ of
$E^\times$ such that
\[
 \Sw_E(\chi)=s,\qquad
 \{\chi^g|_{U_E^1}:g\in B\}\ \text{has cardinality }n .
\]
\end{lemma}

\begin{proof}
Write $U^i=U_E^i$ and fix a uniformizer $\pi$ of $E$.
First choose any quadratic character $\chi_0$ of Swan exponent $s$.
To see existence, consider the image of $U^s$ in
$E^\times/(E^{\times 2}U^{s+1})$. If $y^2\in U^1$ then $y\in U^1$.
For $h=v_E(y-1)<e_E$, one has $v_E(y^2-1)=2h$, and for
$h\ge e_E$ this valuation is at least $2e_E$. Thus for $s$ odd and
$s<2e_E$, the whole quotient $U^s/U^{s+1}$ injects.
At $s=2e_E<\infty$ the only squares to consider are
$(1+2z)^2=1+4(z+z^2)$ with $z\in\OO_E$. In coordinates given by $4$
their residues form the proper subspace $\{a+a^2:a\in k\}$ of $k$.
In either case a nonzero linear functional on the image extends to
the ambient $\F_2$-space.

Let $\mathcal X$ be the character group of
$E^\times/(E^{\times 2}U^4)$. We vary $\chi=\chi_0\theta$ over
$\theta\in\mathcal X$. As $e_E\ge2$, the preceding argument for
$s=3$ shows that the restrictions of $\theta$ to $U^3/U^4$
run uniformly over the entire dual of $k$. If $s=3$, a fraction
$1/q$ of the choices cancel the character on this quotient.
If $s>3$, every choice preserves the Swan exponent.

Fix $1\ne g\in B$. Use multiplicative representatives $[x]\in\OO_K$
for $x\in k$, with $[0]=0$. Since $B_2=1$, write
\[
 g\pi\equiv\pi+[a]\pi^2+[b]\pi^3\pmod{\fp_E^4},\qquad a\ne0 .
\]
For $u_x=1+[x]^2\pi$, division gives
\[
 \frac{g u_x}{u_x}
 \equiv 1+[a][x]^2\pi^2+\bigl([b][x]^2-[a][x]^4\bigr)\pi^3
 \pmod{\fp_E^4}.
\]
Choose $c\in k$ with $c^2=a$. Divide further by
$(1+[c][x]\pi)^2$. The result belongs to $U^3$, with image in
$U^3/U^4$ equal to
\begin{equation}\label{eq:additive}
 L_g(x)=b x^2-a x^4-\kappa c x,\qquad
 \kappa=\overline{2/\pi^2}\in k.
\end{equation}
The last term accounts for the case $e_E=2$. This is an
$\F_2$-linear map given by a polynomial of degree four, so its kernel
has at most four elements.

If $\chi^g$ and $\chi$ agree on $U^1$, then
$\theta(g u_x/u_x)=\chi_0(g u_x/u_x)^{-1}$ for every $x\in k$.
Since $\theta$ kills squares, these conditions prescribe its values
on the image of $L_g$, a group of order at least $q/4$.
They hold for at most a fraction $4/q$ of $\mathcal X$.
The total excluded fraction is therefore at most $(4(n-1)+1)/q<1$.
\end{proof}

\begin{proof}[Proof of the converse in Theorem~\ref{thm:orth}]
Let $n=2^r$ with $r\ge1$. Choose a finite unramified extension $K/F$
whose residue field $k$ has order $q>4(n-1)+1$. The group
$U_K^1/U_K^2\simeq k^+$ admits $r$ independent quadratic characters.
Extend them trivially on a uniformizer and on the lifts of $k^\times$.
By local class field theory they define an elementary abelian
extension $E/K$ of degree $n$. All nontrivial characters of
$\Gal(E/K)$ have Swan exponent one, so the extension is totally
ramified with its only break at one. We have $e_E=ne_F$.

For a proposed value $s$, choose $\chi$ by Lemma~\ref{lem:orbit}.
Let $M_s/E$ be the compositum of the quadratic extensions defined by
all its conjugates. Then $M_s/K$ is Galois with group a $2$-group.
The residue degree of $M_s/E$ divides two since its Galois group
is elementary abelian and its residue field quotient is cyclic.
As $E/K$ is totally ramified, the same holds for $M_s/K$.

Let $F'/K$ be the unramified quadratic extension, independent of $s$.
Then $M_sF'/F'$ is totally wildly ramified. Put $E'=EF'$,
$G'=\Gal(M_sF'/F')$ and $H=\Gal(M_sF'/E')$.
The character $\chi'$ obtained by restricting $\chi$ to the absolute
Galois group of $E'$ factors through $H$. Local reciprocity identifies the image of $U_E^1$ with that of
wild inertia in each finite abelian quotient. Unramified base change
preserves wild inertia and the positive ramification filtration.
Thus $\Sw_{E'}(\chi')=s$ and the $n$ conjugates of $\chi'$ remain
distinct. They occur on restriction of $V=\Ind_H^{G'}\chi'$ to $H$,
each with multiplicity one. Their lines are permuted transitively,
so $V$ is irreducible. Its signed permutation matrices preserve the
standard symmetric form.

The only upper break of $G'/H$ is one. By compatibility of upper
numbering with quotients, $G'_i\subset H$ for every $i\ge2$, whence
$H_i=G'_i$ there. At the first group both $V$ and $\chi'$ contribute
one to their respective gaps. For $i\ge2$ the $n$ conjugate characters
give the same value of $b_{H_i}$, and the change of denominator exactly
cancels their multiplicity. Consequently
\[
 D_{F'}(V)=1+\sum_{i\ge2}\frac{|H_i|}{|H|}b_{H_i}(\chi')
          =D_{E'}(\chi')=\Sw_{E'}(\chi')=s .
\]
The same calculation with fixed-space codimensions gives
$\Sw_{F'}(V)=n+s-1$ and hence $\Delta_{F'}(V)=n-1$.
The field $F'$ works for the entire list, including the infinite list
in characteristic two. If $F$ has residue field of size $q_0$, we may
take $[F':F]=2b$ for any $b\ge1$ with $q_0^b\ge4n$.
\end{proof}

\begin{example}\label{ex:dihedral}
The lower endpoint already occurs over $F=\F_4((t))$.
Take $b\in\F_4\setminus\F_2$ and let
\[
 x^2-x=t^{-1},\qquad y^2-y=bt^{-1},\qquad z^2-z=bx/t .
\]
Set $K=F(x)$ and $L=K(y,z)$. An Artin--Schreier equation with a pole
of odd order $h$ has break $h$. Indeed the extension is totally
ramified, and multiplying the root by the $(h+1)/2$ power of a base
uniformizer gives a uniformizer moved by an element of valuation
$h+1$. Thus $K/F$ has break one. Over $K$, we have $v_K(x)=-1$.
Replacing $y$ by $y-\sqrt b\,x$ gives right side $(b+\sqrt b)x$.
The characters defined by $y$ and $z$ over $K$ have breaks one and
three, and their product has break three. Hence $L/K$ is totally
ramified of degree four.
The involutions
\[
 (x,y,z)\longmapsto(x+1,y,z+y),\qquad
 (x,y,z)\longmapsto(x,y+1,z)
\]
generate a dihedral group of order eight. Inducing the character
defined by $z$ from $K$ gives an irreducible orthogonal $V$ since
its conjugate differs by the character of $y$. Formula~\eqref{eq:induction}
gives $\Sw_F(V)=4$. The tensor square is the regular representation
of the quotient by the center, and its three nontrivial characters
all have break one. One of them is $\det V$. The Swan exponents of
$V,\Sym^2V,\ext V$ are therefore $4,2,1$, giving $D_F(V)=3$.
\end{example}

\section{Orthogonal equality over a fixed field}\label{sec:equality}

We now allow arbitrary $G$. We first give obstructions to equality
and then construct examples over every $F$.

\subsection{Multiplicity on wild inertia}
Suppose that $V$ is irreducible, orthogonal and wildly ramified, and
that $D_F(V)=0$. By normality, $V^P=0$. Theorem~\ref{thm:main} shows
that all irreducible constituents of $V|_P$ are symplectic. In the
decomposition
\[
                  V|_P=\bigoplus_S S\otimes M_S
\]
the distinct isotypic summands are mutually orthogonal, since each
$S$ is self-dual. On each summand the symmetric form is the product of
an alternating form on $S$ with a nondegenerate alternating form on
$M_S$, by Schur's lemma. Thus both dimensions are even, so $4\mid\dim V$.
Also $\Sw_F(V)$ is even. Indeed,
\[
 [I:P]\Sw_F(V)=\sum_S\dim(M_S)\Sw_{L^P}(S),
\]
and $[I:P]$ is odd.

\begin{lemma}\label{lem:twist}
Under these hypotheses $V|_I$ has no self-dual irreducible
constituent. Furthermore, $V\simeq V\otimes\omega_{\rm nr}$,
where $\omega_{\rm nr}$ is the unramified quadratic character of $F$.
\end{lemma}

\begin{proof}
Recall that an irreducible complex representation restricts without
multiplicity to a normal subgroup with cyclic quotient. To see this,
fix a constituent. It extends to its stabilizer, since an intertwiner
for a lift of a generator of the cyclic quotient of the stabilizer
can be rescaled to satisfy the required power relation. The multiplicity
space is then an irreducible representation of that cyclic quotient,
so has dimension one.

Apply this first to $G/I$ and then to $I/P$. A self-dual irreducible
constituent of $V|_I$ would inherit a nondegenerate symmetric form
because it occurs once. Its restriction to $P$ would be a sum of
distinct symplectic irreducibles, which cannot support such a form.
Thus the constituents of $V|_I$ occur in distinct dual pairs.
They form one orbit under $G/I$, of even length $r$. In particular
$r$ divides the residue degree. The stabilizer of a constituent has
index $r$ and lies in the kernel of the quadratic character of $G/I$.
Since $V$ is induced from this stabilizer, twisting by that character
preserves $V$.
\end{proof}

\subsection{A symplectic representation at equality}
Let $\Gamma_F$ be the absolute Galois group and $P_F$ its wild
inertia subgroup. The following construction realizes the parameters
of \cite[Remark~3.7]{HO} over every $F$. A quaternion example in
mixed characteristic already occurs in \cite[\S7.3]{AM}.

\begin{lemma}\label{lem:two}
There is a two-dimensional symplectic representation $U$ of $\Gamma_F$
whose restriction to $P_F$ is irreducible and for which
\[
 \bigl(\Sw_F(U),\Sw_F(\Sym^2 U),\Sw_F(\ext U)\bigr)=(3,3,0).
\]
\end{lemma}

\begin{proof}
Choose a quadratic character $\omega$ of $F^\times$ of Swan exponent
one. For instance, extend a nontrivial character of $U_F^1/U_F^2$
trivially on a uniformizer and on the multiplicative representatives
of the residue field. Let $E/F$ be the corresponding totally ramified
quadratic extension. Choose a finite order character $\chi$ of
$E^\times$ such that
\[
                    \chi|_{F^\times}=\omega,\qquad \chi(U_E^3)=1.
\]
This is possible since $F^\times\cap U_E^3=U_F^2$ and the image of
$F^\times$ in $E^\times/U_E^3$ has finite index. The character
extends across each cyclic step by taking a suitable root of its value
on a power of the new generator.

Inclusion induces an isomorphism $U_F^1/U_F^2\simeq U_E^2/U_E^3$,
by injectivity and equality of orders. Also, as $e_E\ge2$,
squaring induces an isomorphism $U_E^1/U_E^2\to U_E^2/U_E^3$.
It follows that $\Sw_E(\chi)=2$ and $\Sw_E(\chi^2)=1$.
For the nonidentity automorphism $\gamma$ of $E/F$ we have
$\chi^\gamma=\chi^{-1}$ because $\omega$ kills norms. These two
characters are distinct even on $P_E$, since $\chi^2$ is wildly
ramified. As $P_F$ maps onto $\Gal(E/F)$ and
$P_F\cap\Gamma_E=P_E$, the two lines in
$U=\Ind_{\Gamma_E}^{\Gamma_F}\chi$ are interchanged by $P_F$.
This proves irreducibility on $P_F$.

In a coset basis the determinant is the permutation sign times
$\chi$ evaluated on the transfer. Hence it equals
$\omega\,\chi|_{F^\times}$ by local reciprocity. Thus $\det U=\one$ and $U$ is
symplectic. Taking the squares of the two basis vectors and their
symmetric product gives
\[
              \Sym^2 U\simeq\Ind_{\Gamma_E}^{\Gamma_F}\chi^2
                               \oplus\omega .
\]
Indeed the product line and the determinant line differ by the
permutation sign $\omega$. Applying~\eqref{eq:induction} to $\chi$
and $\chi^2$ proves the claim.
\end{proof}

\subsection{A tame symplectic factor}
Fix $k\ge1$, let $q$ be the size of the residue field of $F$ and put
$m=q^k+1$. The order of $q$ modulo $m$ is $2k$. Indeed $q^k\equiv-1$
and every proper divisor of $2k$ is at most $k$. Over the unramified
extension of degree $4k$, adjoin an $m$th root of a uniformizer of
$F$. This gives a tame Galois extension of $F$. Its group is generated
by an inertia generator $\tau$ of order $m$ and a lift $\Phi$ of
arithmetic Frobenius of order $4k$ fixing the chosen root, with
$\Phi\tau\Phi^{-1}=\tau^q$.

Let $\zeta$ be a primitive complex $m$th root of unity. On the basis
$e_0,\ldots,e_{2k-1}$ define a representation $W$ by
\[
 \tau e_j=\zeta^{q^{-j}}e_j,\qquad \Phi e_j=e_{j+1},\qquad
                       e_{j+2k}=-e_j .
\]
Exponents are computed modulo $m$. These operators satisfy the stated
relations. The inertia characters are distinct and Frobenius is
transitive on their lines, so $W$ is irreducible. The alternating form
determined by
\[
                  \langle e_j,e_{j+k}\rangle=1\quad(0\le j<k)
\]
and zero on the remaining unordered pairs is nondegenerate.
Inertia preserves it since the paired characters are inverse.
Frobenius preserves it as well, the last pair mapping to
$(e_k,-e_0)$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:exist}]
Let $U$ be as in Lemma~\ref{lem:two} and take $V=U\otimes W$.
The product of the alternating forms is symmetric and nondegenerate.
As $W$ is tame and $U|_{P_F}$ is irreducible,
\[
 \End_{P_F}(V)=1_U\otimes\End(W),\qquad
 \End_{\Gamma_F}(V)=1_U\otimes\End_{\Gamma_F}(W)=\C .
\]
Thus $V$ is irreducible. This computation allows the fields cut out by
$U$ and $W$ to intersect.

Tensoring with a tame representation multiplies a Swan exponent by
its dimension. Decomposing the two squares according to the signs of
the interchanges on $U^{\otimes2}$ and $W^{\otimes2}$ gives
\[
 \begin{aligned}
 \Sym^2 V&\simeq(\Sym^2 U\otimes\Sym^2 W)
                    \oplus(\ext U\otimes\ext W),\\
 \ext V&\simeq(\Sym^2 U\otimes\ext W)
                    \oplus(\ext U\otimes\Sym^2 W).
 \end{aligned}
\]
As $\ext U$ is trivial, the three Swan exponents are
$6k$, $3\dim\Sym^2 W=3k(2k+1)$ and $3\dim\ext W=3k(2k-1)$.
Their signed sum is zero. Necessity and the unramified twist were
proved at the beginning of the section.
\end{proof}

In particular, the case $k=1$ has Swan exponents $(6,9,3)$.
It shows exactly what goes wrong if the orthogonal strictness
assertion in \cite[Conjecture~3.14]{HO} is taken without the standing
assumption $G=G_1$.

\section*{Formalization}

The \href{https://github.com/mengxing2514/henniart-oi-swan-lean/tree/1f128021b4deae60be3339fb46da2aba10f9528c}{accompanying formalization} uses Lean~4.36.0 \cite{Lean} and
Mathlib \cite{Mathlib}. The declaration
\texttt{Swan.LocalField.henniart\_oi} proves~\eqref{eq:main}
for arbitrary finite-dimensional complex representations. The lower
groups are defined by their action on the ring of integers, and the
two squares are the eigenspaces of interchange on the tensor square.
The declaration \texttt{Swan.swanExponent\_formula} identifies the
exponent with~\eqref{eq:swan}. The formal proof obtains the character
estimates from norms in quadratic towers, so local reciprocity is
not an additional hypothesis of the comparison.

The declaration \texttt{Swan.LocalField.mixed\_bound}
proves~\eqref{eq:mixed}. In the totally wildly ramified case
\texttt{Swan.DVR.nonsymplectic\_gap} gives $D_F(V)\ge1$ for a
nontrivial irreducible representation that is not symplectic.
The truncation argument and Theorems~\ref{thm:orth}
and~\ref{thm:exist} are proved here on paper.

\section*{Acknowledgment}
OpenAI Codex assisted with the mathematical arguments, the Lean
formalization, and the preparation of the manuscript.

\end{document}